\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs,mathtools,microtype}
\usepackage[hidelinks]{hyperref}
\usepackage{listings}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\R}{\mathcal R_q}
\newcommand{\Z}{\mathbb Z}
\newcommand{\Q}{\mathbb Q}
\newcommand{\supp}{\operatorname{supp}}
\title{Cyclotomic Collisions in a Point-Flipping Ant:\\
A Cubic First-Collision Law for Odd Multiples of Three}
\author{T. daesaka}
\date{1 January 2027\\Revised manuscript (Hexagon version 2)}
\begin{document}
\maketitle
\begin{abstract}
We study an all-white point-flipping ant turning through $\pm2\pi/q$
on the complex plane. The augmentation ideal of a cyclic integral
group ring separates ordinary revisits from cyclotomic collisions,
where distinct formal positions have the same complex evaluation.
For every odd multiple of three $q\ge33$ we prove the first
cyclotomic-collision time
\[
 a(q)=(1921q^3-2038q^2-573q+738)/72.
\]
The proof is computer-assisted. An explicit parameterized turn word
is realized by the formal ant, and two primitive-root embeddings
localize all geometric coincidences. To exclude mixed cyclotomic
relations we compress differences, use Mann's theorem and develop
a prime-removal inequality based on residue support capacities.
This reduces the infinite parameter range to a finite list of 33
cases. Shape restrictions, exact edit bounds and alternating CRT
boxes, together with earlier direct checks, exclude 31. The last
two, $q=1155$ and $1365$, are verified exhaustively using rotational
compression, finite-field equality buckets and exact integral
cyclotomic division. All preterminal nonformal collisions are
excluded; the endpoint has a nonzero three-cycle difference.
The complete reproducibility supplement contains the generators,
integer and SMT audits, and finite verification code and logs.
\end{abstract}

\noindent\textbf{Keywords:} Langton's ant; cyclotomic integers;
roots of unity; self-interacting walks; motion words; computer-assisted proof.\\
\textbf{MSC 2020:} 37B15, 11R18, 68R15.
\section{Model and status of the cubic law}
Langton's ant illustrates the complexity that arises from simple
local rules \cite{langton,gajardo}. Symbolic ant dynamics on graphs
were studied by Gajardo \cite{gajardo2003}. Related project work
uses motion-word calculus and open-neighborhood flips on Lie
groups \cite{motionword,liegroup}. The contribution here
is not the introduction of symbolic ants or vanishing-sum theory,
but the first-collision law for the stated point model. The first public
version of the present paper \cite{previous} established a general
cubic upper bound and an equality theorem with arithmetic
restrictions. This revision removes those restrictions; it replaces
the previous theorem by a general computer-assisted proof, rather
than presenting a separate collision model. Here colors are assigned to points,
rather than to square cells. Let $q$ be odd, $\zeta=e^{2\pi i/q}$,
$z_0=0$, and $h_0=0$. Initially all points are white. At time $t$ the
ant turns left if $z_t$ is white and right otherwise, flips that color,
and moves according to
\[
 h_{t+1}=h_t+\epsilon_t\pmod q,\qquad
 z_{t+1}=z_t+\zeta^{h_{t+1}},\quad \epsilon_t\in\{1,-1\}.
\]
Write $L$ and $R$ for the two turns. In the ring
$\R=\Z[X,X^{-1}]/(X^q-1)$ define $W_0=0$ and
$W_{t+1}=W_t+X^{h_{t+1}}-X^{h_{t+1}+1}$.
Then $W_t(1)=0$ and $W_t(\zeta)=(1-\zeta)z_t$.
We use representatives with exponents in $[0,q-1]$ for formal equality.
A cyclotomic collision is a pair $s<t$ with distinct formal positions
but $W_s(\zeta)=W_t(\zeta)$; let $a(q)$ be its first terminal time
in the actual all-white ant. The formal ant instead colors $W_t$.
The two ants coincide until the first cyclotomic collision.

Hereafter $q=6n+3=3m$, $m=2n+1$, $n\ge5$. Define the lattice
\[
 K_3=\{f\in\R:f(1)=0,\ X^mf=f\},\qquad
 C_r=X^r+X^{r+m}+X^{r+2m}.
\]
It is generated by differences of the $C_r$; every element vanishes
at $\zeta$. A pure three-cycle difference means a nonzero element of
$K_3$. Other prime-cycle and mixed relations may occur in the full
cyclotomic kernel \cite{mann,lamleung}.

\begin{theorem}[First geometric cyclotomic collision]\label{thm:main}
For all $q=6n+3\ge33$, the actual all-white point-flipping ant
has first cyclotomic collision at
\[
 \boxed{a(q)=N(q):=\frac{1921q^3-2038q^2-573q+738}{72}.}
\]
A witness to the collision is a visit
$D(q)=(7q^2+21q+36)/6$ steps earlier.
The formal difference is $C_r-C_{r+2}$ and the terminal heading
is $r=(q-33)/6$.
\end{theorem}
Throughout, a candidate word is a \emph{prescribed} sequence of turns.
Section~\ref{sec:color} proves that the all-white formal ant
always selects this word; Section~\ref{sec:arithmetic} addresses
the arithmetic conditions implying that the geometric ant follows it. The complete proof of Theorem~\ref{thm:main} is given in Section~\ref{sec:finite}.

\section{The word and its cubic length}
The exact word is defined in Appendix~\ref{app:word}:
\[
 S_q=A_qG_q^{q-1}T_q. \tag{2.1}
\]
Write $P=L^q$, $U=RP$, $V=PR$, and $Z=LRPR^2$. The initial part
of $T_q$ is $B_0$ (distinct from the shared subword $B$ in the
appendix). It is followed by $k=(m-5)/2=n-2$ complete staircase
stages $H_j$ and an incomplete stage $J$ of index $n-1$.
For $j\ge2$ the complete stage is
\[
 H_j=R^{q-2j}LU^2RZ^{j-1}LU^3RL^2U^{q-4-2j}R^2V^{2j}P.
\]
For $H_1$ replace $LU^2RZ^{j-1}$ by $LRPR^2$. For $J$ use $j=n-1$
and replace the final $U^{q-4-2j}R^2V^{2j}P$ by $U^{m+1}RL^m$.

\begin{theorem}[Kinematic cubic identity]\label{thm:length}
For every $n\ge5$, $|S_q|=N(q)$ and the prescribed sequence has
a terminal pure three-cycle collision with gap, difference and
heading as in Theorem~\ref{thm:main}, in the sense that a visit
at the stated earlier time collides with the endpoint.
\end{theorem}
\begin{proof}
Direct addition of lengths from the explicit word gives
\[
\begin{array}{ll}
 |A_q|=3q(4q-3), & |G_q|=(53q^2-37q-44)/2,\\
 |T_q|=(13q^3+338q^2+327q-846)/72.&
\end{array}
\]
In particular $|B_0|=(13q^2+11q-18)/2$, $|H_1|=q^2+3q+7$,
and $|H_j|=q^2+3q+5+j(q+2)$ for $j\ge2$.
Their sum in (2.1) gives the cubic, without polynomial fitting.
The motion $(D,h)$ of a word at heading zero composes by
$(D_1,h_1)(D_2,h_2)=(D_1+X^{h_1}D_2,h_1+h_2)$.
In particular $L^a$ has displacement $X-X^{a+1}$, and $R^a$
has displacement $X^{-a}-1$. The net headings of $A_q,G_q,B_0,H_j,J$
are $2,4,2,1,-3$ respectively. The terminal heading is $n-5$.

In $H_k$, the exponent $q-4-2k$ equals $2m+1$. Split the $P$
in the $m$-th copy of $RP$ after $2m-2$ steps. The remaining suffix is
\begin{align*}
 &L^{m+2}(RP)^{m+1}R^2P(RP)^{m-5}R^{2m+3}\\
 &\quad LRPRPRLRP(R^2LRP)^{(m-5)/2}
 (RP)^2RL^2RP(RP)^mRL^m.
\end{align*}
Remove full $P$ turns and count the consecutive intervals of
arrival headings. Each direction occurs $7(m+1)/2$ times, with one
extra occurrence in the six directions congruent to $r$ or $r+1$
modulo $m$. This yields length $D(q)$ and displacement $C_r-C_{r+2}$,
nonzero in the ring but zero at $\zeta$.
The exact Laurent identities are reproducible by
\texttt{symbolic.py}.
\end{proof}
This theorem locates an earlier colliding visit of the prescribed
sequence. It locates a witness rather than asserting that this is the \emph{last} prior visit to the point.

\section{Rotation structure and prefix templates}
At heading zero the displacement of $G_q$ is the fixed polynomial
\begin{equation}\label{eq:d}
 d=-X^{-3}-X^{-2}-X^{-1}-1+2X-2X^2-2X^3
       +5X^4+3X^5-3X^6+X^7.
\end{equation}
The displacement of $A_q$ is
$w_A=X^{-1}-2-X+3X^2+X^3-3X^4+X^5$.
For a local prefix position $v$ in $G_q$, its visit in block $i$ is
\[
 W=w_A+X^2\left(\sum_{\ell=0}^{i-1}X^{4\ell}d+X^{4i}v\right),
 \quad 0\le i\le q-2. \tag{3.1}
\]
The sum of $q$ full blocks is zero, since $\gcd(4,q)=1$ and
$d(1)=0$. The start of $T_q$ is $w_A-X^{-2}d$, heading $-2$.
Under the injective affine transform
$Y=X^{-2}(1-X^4)(W-w_A)-d$, (3.1) becomes
$Y=X^{4i}[(1-X^4)v-d]$. This is the rotation symmetry used in the
finite verification.

Let $w_B=w_A+X^{-2}(D_{B_0}-d)$, where
$D_{B_0}=-X^{-3}+X^{-2}-1-2X^3+X^4+2X^5$.
The stage displacement is $b-X^{2j+2}$, where
$b=X^{-3}+X^{-2}-X^{-1}-1+X$.
Set $c=X^{-3}+2X^{-2}+X^{-1}-1$, so that $b=1+(1-X)c$.
For a local prefix $v_j$ in stage $j\ge2$, including $J$,
\[
 W_j=w_B+c+\sum_{\ell=1}^{j-1}
     (X^{\ell-1}-X^{3\ell+1})+X^{j-1}(v_j-c). \tag{3.2}
\]
For exclusion purposes the first complete stage joins the earlier
prefix $T_0=B_0H_1$.

The symbolic generator compiles each departure into a template
with affine exponents, affine local index domains and a turn sign.
It composes the above Laurent identity and exact geometric sums
for the inner repetitions with heading $\pm1,\pm2$.
All divisions in Laurent polynomials are checked exactly.
The generated local template counts and coefficient bounds are:
\begin{center}
\begin{tabular}{lrrr}
\toprule
Local word & Templates & Max. terms of $v$ & Max. $\|v\|_1$\\
\midrule
$A_q$&137&12&16\\
$G_q$&390&16&26\\
$T_0$&112&12&14\\
$H_j$ ($j\ge2$)&26&8&8\\
$J$&24&8&8\\
\bottomrule
\end{tabular}
\end{center}
The last two families also satisfy
$|\supp(v_j-c)|\le8$, $\|v_j-c\|_1\le9$.
These counts are before parameter-dependent cancellation of terms,
hence are valid upper bounds in the group ring. The companion
\texttt{local\_shapes.py} derives the local polynomials; the
689 transformed templates and concrete audits are in
\texttt{templates.py}.

\section{Galois localization of coincidences}
Position equality at $\zeta$ implies equality at every primitive
$q$th root by Galois conjugacy, regardless of the prime factors
responsible for the equality.

\begin{lemma}[Local bounds]\label{lem:bounds}
For $q\ge333$ choose $x_4=\zeta^a$ with $4a\equiv1\pmod q$.
Choose $x_3=\zeta^{m+\eta}$, $\eta=\pm1$, so that $3\nmid m+\eta$.
Both are primitive. At $x_4$,
\[
 11<|d|<13,\quad |v_A|<11,\quad |v_G|<16,\quad
 |v_{T_0}|<8,\quad |v_H|,|v_J|<7.
\]
At $x_3$, $|d|<14$, $|v_G|<16$, $|v_A|<10$, $|v_{T_0}|<11$,
$|v_H|,|v_J|<5$, $|w_B-w_A|<9$ and $|b|<3$.
\end{lemma}
\begin{proof}
The respective angles differ from $\pm\pi/2$ and $2\pi/3$
by at most $\pi/(2q)$ and $2\pi/q$.
Group terms with identical variable parts of their exponents;
factor out a unit monomial, and translate each fixed cluster to
start at exponent 0. Its modulus at angle $\alpha+\delta$ is
bounded by
$|\sum c_e e^{ie\alpha}|+|\delta|\sum |c_e|e$.
At $i$ and at $\omega=e^{2\pi i/3}$ the squared first modulus
is an integer: $(a_0-a_2)^2+(a_1-a_3)^2$ or $a^2-ab+b^2$
in basis $1,\omega$. The rational upper-bound computation applied
to all 689 local templates is in \texttt{embedding\_exact.py}.
It uses integer square roots rounded upward and $\pi<22/7$.
For $d$, the moduli at $\pm i$ and $\omega$ are
$\sqrt{136}$ and $\sqrt{147}$ with Lipschitz constant $78$.
For $b$ at $\omega$ the corresponding values are $\sqrt7$ and $7$;
for $D_{B_0}-d$, $\sqrt{57}$ and $57$. These estimates yield
the listed inequalities.
\end{proof}

\begin{theorem}[Galois localization]\label{thm:local}
For every $q\ge333$ any complex-position coincidence in the
prescribed word satisfies:
\begin{enumerate}
\item two main blocks have cyclic block separation at most four;
\item a main block and $A$ or $T_0$ have main-block index at
cyclic distance at most five from zero;
\item a main block and a staircase visit have main-block index
at cyclic distance at most seven from zero;
\item two staircase visits have stage separation at most 21;
\item a staircase visit coinciding with an earlier-part visit
in $A$, $G$, or $T_0$ has stage index at most 83.
\end{enumerate}
The statements include formal revisits and all arithmetic coincidences.
\end{theorem}
\begin{proof}
For $x_4$, by (3.1) two main-block visits at cyclic separation $s$
require
\[
 |d(x_4)|\,\frac{|\sin(\pi s/q)|}{\sin(\pi/q)}<32.
\]
The ratio is at least $2\min(s,q-s)/\pi$, giving item 1.
A main block meeting $A$ or $T_0$ has the analogous bound with
right hand side at most $39$: the distance of $A$ from $w_A$
is less than $11+12=23$, of $T_0$ less than $13+8=21$,
and the main-block local term less than 16. This proves item 2.
The staircase base distance from $w_A$ at $x_4$ is less than
$13+8=21$. Since $|b(x_4)|<4$ and
$|1-x_4|,|1-x_4^3|>4/3$, the two geometric sums together
are bounded by $7.5$, and the local prefix by 7.
With the main-block bound 16 added, the right-hand side is
$51.5$, giving item 3.

For two staircase stages of separation $s<m/2$, at $x_3$ the
sum of $s$ consecutive $X^{3\ell+1}$ terms has modulus at least
$2s/\pi$ because $x_3^3=e^{\eta2\pi i/m}$.
The other geometric sum contributes less than
$2|b|/|1-x_3|<18/5$, the two local prefixes less than 10.
Thus $2s/\pi<13.6$, giving item 4.
At $x_3$, $|1-x_3^4|>3/2$, so the main blocks have distance
from $w_A$ less than $14(4/3)+16$, and from $w_B$ less than 44.
The earlier $A,T_0$ bounds are smaller. The same comparison
gives $2(j-1)/\pi<44+18/5+5=52.6$, hence $j\le83$.
\end{proof}

\section{Uniform pure three-cycle exclusion}
The following integer-arithmetic checks address the prescribed
word. They are parameter-uniform: the integer $n$ is a free
variable with a lower bound, not a fixed list of simulation
parameters. UNSAT means that the exact formula of integer
linear arithmetic has no solution. We rely on the Z3 integer
SMT engine, not an independently kernel-checked proof object;
the supplement regenerates and reruns every query.

\subsection{Cluster test}
A difference is written as $\sum_l X^{a_l}f_l(X)$ with affine
base exponents and fixed Laurent polynomials. Translate each
$f_l$ to start at exponent 0; its width is its largest exponent.
For the localized earlier comparisons there are at most five
nonzero clusters, of total width at most 41.

\begin{lemma}[Three-phase rejection]\label{lem:cluster}
Suppose $0\ne f\in K_3$ is represented by at most five nonzero
clusters whose total width is less than $m$. Some subset of
clusters partitions into three nonempty groups of coefficient
sum zero. Any singleton groups of that partition have identical
translated shapes. If precisely two clusters are left outside
the partition, their shapes are negatives of one another.
A single leftover cluster is impossible.
\end{lemma}
\begin{proof}
Project the supporting intervals to the residue circle of length
$m$ and connect overlapping intervals. Each component lifts
to an interval on a line because its total width is less than $m$.
Its clusters then have fixed phase labels in $\Z/3\Z$.
The polynomial sum in each of the three phases must be equal,
because $X^mf=f$. A nonzero component therefore contains
at least three clusters; with at most five there is only one
nonzero component. Its common phase polynomial has coefficient
sum zero by $f(1)=0$. Singleton shapes must be equal up to
translation. All other components contribute zero, requiring
at least two clusters per such component. Two must be
opposite translations of the same shape.
\end{proof}
This lemma is a rejection criterion, not a sufficiency criterion.

\subsection{Exact residue formula}
For a sparse difference $f=\sum_l d_lX^{a_l}$, introduce
$0\le r_l<m$ and $p_l\in\{0,1,2\}$ satisfying
$a_l=r_l+zm$ with $p_l=z\bmod3$. Because the exponents
are affine and bounded by a fixed multiple of $q$, the
quotient $z$ ranges over an explicitly bounded set of integers.
For each occupied residue let
\[
 c_{l,p}=\sum_{k:r_k=r_l,\ p_k=p}d_k.
\]
The equalities $c_{l,0}=c_{l,1}=c_{l,2}$ for every $l$ and the
inequality $\bigvee_l(c_{l,0}\ne0)$ are exactly $0\ne f\in K_3$.
All original affine index domains are retained. Quotient bounds
in the scripts are conservative and obtained by rational interval
bounds. This is an exact Presburger expression.

\subsection{Staircase internal pairs}
For stages $a\le b$, $s=b-a$, formula (3.2) gives a dense part
$F=\sum_{\ell=a}^{b-1}(X^{\ell-1}-X^{3\ell+1})$ and at most
16 sparse corrections. The dense part lies in an interval shorter
than $2m$ and has at least $2s-2\lceil s/3\rceil$ nonzero entries.
If the result is periodic of period $m$, each residue with a
nonzero dense coefficient requires at least one edit, and each
has at most two occupied phases. Hence the dense part has at
most 32 nonzero entries. If $3\nmid m$, the positive and
negative sets are separately injective modulo $m$, and opposite
signs in one residue need two edits; then the nonzero count
is at most 16. Thus $s\le25$, or $s\le13$ if $3\nmid m$.

The dense coefficient at $r+pm$ is an indicator of
$[a-1,b-2]$ minus an indicator of $[3a+1,3b-2]\cap(1+3\Z)$.
A nonzero dense-only residue cannot be periodic because phase
two is zero. The formula therefore checks coverage by the sparse
residues for up to 25 offsets of each interval, and the
three-phase equalities at every sparse residue.
The 26 $H$ and 24 $J$ templates yield $26\cdot50+24\cdot25/2=1600$
ordered $H/H,H/J$ and unordered $J/J$ comparisons. All 1600
return UNSAT for $n\ge5$. As a positive control, the known
penultimate-stage visit and terminal endpoint return SAT at $q=33$.
The conclusion excludes the terminal endpoint.

\subsection{Earlier pairs}
Main-block circular shifts are reduced by Theorem~\ref{thm:local}.
The sum over $q$ full blocks is zero, so negative near-zero
indices are represented by subtracting preceding blocks.
The complete earlier comparison results are:
\begin{center}
\begin{tabular}{lrrr}
\toprule
Pair classes & Before rejection & SMT queries & UNSAT\\
\midrule
$A/A$ ($n\ge5$)&9,453&9,453&9,453\\
$G/G$, gaps $0$--$4$&684,645&4,310&4,310\\
$A/G$, shifts $-5$--$5$&587,730&4,142&4,142\\
$T_0/G$, shifts $-5$--$5$&480,480&2,486&2,486\\
$A/T_0$&15,344&93&93\\
$T_0/T_0$&6,328&21&21\\
Staircase internal&1,600&1,600&1,600\\
\bottomrule
\end{tabular}
\end{center}
Apart from $A/A$ and staircase internal, these queries have
$n\ge55$. The maximum total widths in the five earlier rows
between $A/A$ and the staircase are 36, 37, 41, 17 and 12,
so Lemma~\ref{lem:cluster} applies with $m\ge111$. The lower range
is covered by the finite exact verification below.
\subsection{Comparisons crossing into the staircase}
By Theorem~\ref{thm:local}, only stages $2,\ldots,83$ and main
indices of cyclic distance at most seven have to be considered.
Fix the stage number $j$. Then (3.2) is a sparse polynomial of
fixed bounded length. For the incomplete $J$ also fix $n=j+1$;
only $j=54,\ldots,83$ is needed beyond the finite verification
range. Separate the fixed cluster $F_0$ (all exponents constant
after fixing $j$) from the remaining moving clusters. If its width
is less than $2m$ and it contains more than twice as many nonzero
coefficients as there are moving atoms, periodicity is impossible:
every nonzero residue of $F_0$ needs correction, since at least one
phase is empty. At a fixed $q$ for $J$, the sharper direct bound
is the integer Hamming distance to a periodic triple,
$\sum_r(3-\max_z\#\{p:F_0(r+pm)=z\})$.
Reject when this exceeds the number of moving atoms.
Apply Lemma~\ref{lem:cluster} to remaining pairs when its
width hypothesis holds, and finally the sparse residue formula.

There are 6099 earlier templates (137 from $A$, 112 from $T_0$,
and $15\cdot390$ from the allowed main indices). The complete
cross family contains
$6099(82\cdot26+30\cdot24)=17,394,348$ pairs, counted with
their finite stage indices. The support tests and cluster
criterion reject all but 1028 queries; all 1028 return UNSAT.
Every stage $j\ge11$ in the complete-stage family and
every allowed incomplete stage is rejected by the support
test alone. The exact logs for the complete-stage run
and fixed-$q$ incomplete-stage refinement are supplied.

\begin{theorem}[First pure three-cycle collision of the candidate]
\label{thm:pure}
For every $q=6n+3\ge33$, the prescribed word $S_q$ has no
pure three-cycle difference between any two departure visits
before its endpoint. Its first pure three-cycle collision is
at $N(q)$, with a witness difference $C_r-C_{r+2}$ at gap $D(q)$.
\end{theorem}
\begin{proof}
For $q\ge333$, the comparisons just described partition all
pairs of departure visits into earlier-part pairs, staircase
internal pairs and pairs crossing from the earlier part.
The rejection lemmas and a total of 23,133 exact UNSAT
results exclude a nonzero $K_3$ difference in every such
pair (the $A/A$ and staircase-internal formulas also cover
smaller parameters). For the remaining smaller parameters,
Section~\ref{sec:finite} certifies absence of even arbitrary
cyclotomic collisions before the stated time. Theorem~\ref{thm:length}
provides the endpoint witness.
\end{proof}

\section{Uniform realization by the formal ant}\label{sec:color}
The absence of premature nonzero elements of $K_3$ is not, by itself,
a certificate of color legality. We solve this independent problem
by comparing exact formal positions, including ordinary revisits,
and ordering coincident departure visits chronologically.

\subsection{Exact equality by alignment of sparse clusters}
A pair of departure templates gives a formal difference of the form
\[
 F(X)=\sum_{c=1}^k X^{e_c} f_c(X),
\]
where each $e_c$ is an affine integer expression in the common
parameter $n$ and the two visits' indices. Each $f_c$ is a fixed
nonzero integer polynomial normalized to have smallest exponent zero.
Terms with the same affine part are combined before decomposition.
By Theorem~\ref{thm:local}, main-block cyclic separation, staircase
separation and the stage index in a staircase crossing are bounded.
For staircase visits at stages $j$ and $j+d$, the difference of the
dense portions of (3.2) is the finite sum
\[
 \sum_{l=j}^{j+d-1}(X^{l-1}-X^{3l+1}),\qquad 0\le d\le21.
\]
Substitute the second stage index by $j+d$, and use $j=n-1-d$
when the later visit is in the final incomplete stage. This leaves
only affine exponents and fixed coefficients. Main-block comparisons
may use cyclic block indices: the sum of all $q$ blocks is zero in
$\R$ by the augmentation condition and $\gcd(4,q)=1$.

\begin{lemma}[Finite alignment of clusters]\label{lem:alignment}
Suppose $\sum_c\deg f_c<q$. Exact equality $F=0$ in $\R$ is
equivalent to a finite disjunction of conjunctions of congruences
\[
 e_b-e_a\equiv d_{ab}\pmod q,
\]
where all $d_{ab}$ are integer constants obtainable from the fixed
polynomials alone.
\end{lemma}
\begin{proof}
Each cluster occupies an arc of length $\deg f_c$ on the exponent
circle. In every connected union of overlapping cluster arcs the
total width is less than $q$, so the union can be cut and lifted
to an integer line. A zero sum must vanish on each such union.
Choose an unplaced cluster as anchor, with offset zero. If the
current partial sum is nonzero, choose one nonzero coefficient
at position $x$. In a vanishing sum at least one unplaced cluster
must contribute a coefficient of the opposite sign at $x$.
Branch over that cluster and over each of its coefficients of the
required sign, fixing its offset relative to the anchor. Add its
translated polynomial and recurse. When the partial sum is zero,
restart with any remaining cluster as a new anchor.
Every recursion places one cluster, so the search terminates.
Any genuine cancellation has one of the enumerated branches
(even if a zero subset is detached before the whole connected
union is exhausted). Conversely every completed branch describes
translated polynomial sums that are individually zero; imposing
its offset congruences therefore gives $F=0$ in the cyclic ring.
\end{proof}

For the crossing into a complete staircase stage $2\le j\le83$,
the stage can be fixed, and the constant cluster $F_0$ separated
from all moving clusters. If the width of $F_0$ is less than $q$
and its support exceeds the total number of moving atoms, equality
is impossible. At an incomplete staircase stage the parameter is
fixed, $n=j+1$. Fold $F_0$ modulo $q$ and apply the same support
test to the folded polynomial. These tests use exact coefficient
counts, not the vanishing-at-$\zeta$ criterion.
For $q\ge333$, the width hypothesis of Lemma~\ref{lem:alignment}
is checked on all remaining comparisons. This yields the following
finite alignment enumeration; a surviving pair can still have no
solution satisfying the parameter and local-index domains.
\begin{center}
\begin{tabular}{lrr}
\toprule
Pair family & Enumerated & Alignment survivors\\
\midrule
Earlier pairs & 1,783,980 & 11,849\\
Staircase internal & 28,575 & 2,920\\
Earlier vs complete staircase & 13,003,068 & 112\\
Earlier vs incomplete staircase & 4,391,280 & 0\\
\bottomrule
\end{tabular}
\end{center}
In the third row, the support test rejects 13,002,788 comparisons;
the alignment search acts on the remaining 280. In the fourth row,
the folded support test alone rejects every comparison.
The exhaustive branch generator is supplied in
\texttt{formal\_alignment.py}.

\subsection{Affine neighbor maps and chronology}
For a fixed source visit, each alignment branch is a system of
affine congruences for a potentially equal target visit. The latter
has at most two active local indices $u,v$ (indices whose domain
is a singleton are set to zero). Its region and outer block or
stage index are fixed by the pair family, the bounded separation,
and, where relevant, cyclic wrapping. The source and target
domains are exactly the nested repetition and run ranges of the
word. Chronology is given by the lexicographic order of region,
outer index, and the sequence of branch, repetition and run indices
in the syntax tree of the word.

For every alignment branch, the coefficient matrix on the active
target local indices has full column rank; this finite property
is asserted in the companion generator. Select an independent set
of rows. Each selected congruence has the form $\ell=kq$. Bounding
$\ell$ over the visit domains gives affine lower and upper bounds
in $n$. For $n\ge55$, the ratio of an affine bound to $6n+3$ is
monotone or constant, so its extremal values are bounded by its
value at $n=55$ and its limit as $n\to\infty$.
Only a finite interval of integer $k$ is needed. For every choice
of these integers, invert the independent integer coefficient
matrix to obtain the target local indices as rational affine
functions of the source indices. Impose integrality, every target
domain inequality, all remaining congruences, and all outer-index
constraints. This yields a guarded affine map to a coincident visit.
The remaining congruences are likewise expanded over bounded integer
quotient intervals. All guards are thus in quantifier-free linear
integer arithmetic (with only constant-modulus divisibility tests).

The mapping procedure is exhaustive in both directions of every
pair: any equal visit has some enumerated alignment, quotient
choice, and unique solution to the chosen independent equations.
Conversely a true guard implies exact equality and a valid target
visit. Chronological comparisons of guarded maps use the
lexicographic keys just defined.

\subsection{A color criterion without visit counting}
Let $E_t$ be all earlier departures at the formal position of
departure $t$, and $\epsilon_t\in\{+1,-1\}$ its prescribed sign.
The following two conditions, imposed on every departure, are
equivalent to execution of the all-white point-flipping rule:
\begin{enumerate}
\item If $\epsilon_t=-1$, there exists $s\in E_t$ with
$\epsilon_s=+1$.
\item For any $s\in E_t$ with $\epsilon_s=\epsilon_t$,
there exists $r\in E_t$ with $s<r<t$ and
$\epsilon_r=-\epsilon_t$.
\end{enumerate}
Indeed, the first visit to any position must have sign $+1$;
two consecutive visits cannot have the same sign by condition 2.
Conversely a sequence alternating from $+1$ satisfies both conditions.

For each source departure template, let $o_b$ denote the guard
for an opposite-sign earlier neighbor map, and $s_a$ the guard
for a same-sign earlier neighbor map. These guards include strict
temporal precedence. If $t_a,t_b$ are the corresponding
chronological keys, the formula for a color-rule violation is
\[
 \left([\epsilon_t=-1]\land\neg\bigvee_b o_b\right)
 \ \lor\ 
 \bigvee_a\left(s_a\land
  \neg\bigvee_b(o_b\land[t_a<t_b])\right).
\]
It is a quantifier-free integer formula in the parameter and the
source indices, together with their domain. Its satisfiability
would exhibit a concrete illegal prescribed departure.
The generator \texttt{color\_proof.py} constructs one formula
for each of 689 source templates. There are 3,885 distinct
guarded target maps in the resulting neighbor lists.
\begin{center}
\begin{tabular}{lrr}
\toprule
Source region & Queries & UNSAT\\
\midrule
$A$ &137&137\\
$G$ &390&390\\
$T_0$ &112&112\\
Complete staircase $H$ &26&26\\
Incomplete staircase $J$ &24&24\\
\midrule
Total &689&689\\
\bottomrule
\end{tabular}
\end{center}
Every query returns UNSAT; there are no unknown results. All
689 source domains admit an explicit point at $n=55$.
This is a parameter-uniform SMT verification, not a scan of finite
$q$ values. The scripts regenerate the formulas and the included
logs record the outcomes; complete SMT-LIB queries are supplied.
Independent proof-object checking is not part of this work.
As a positive control, removing all earlier neighbors from one
right-turn template produces SAT.

\begin{theorem}[Uniform formal realization]\label{thm:color}
For every $q=6n+3\ge33$, the all-white formal ant in the augmentation
ideal of $\R$ executes the entire prescribed word $S_q$.
\end{theorem}
\begin{proof}
For $q\ge333$, Theorem~\ref{thm:local}, the alignment enumeration,
and the guarded-map construction exhaust all potential earlier
formal coincidences. The 689 UNSAT results establish the two color
conditions throughout the word. For $33\le q<333$, the exact finite
checks of Section~\ref{sec:finite} establish the same property.
Consequently the prescribed signs agree with the color rule at each
departure. Induction in departure order establishes that the formal
ant follows $S_q$.
\end{proof}

Combining Theorems~\ref{thm:length}, \ref{thm:pure} and
\ref{thm:color}, the first nonzero pure three-cycle difference on
the formal-ant trajectory is at $N(q)$ for every $q$ in the
stated range. The geometric ant agrees with the formal ant until
its first cyclotomic collision. To conclude that it executes
$S_q$ for every $q$, one must also exclude other types of
preterminal cyclotomic collision.

\begin{corollary}[Universal cubic upper bound for the geometric ant]
For every $q=6n+3\ge33$, $a(q)\le N(q)$.
\end{corollary}
\begin{proof}
If a nonformal geometric coincidence occurs before $N(q)$, the
bound already holds. Otherwise the geometric ant agrees with the
formal ant through the word by Theorem~\ref{thm:color}; the
nonzero difference $C_r-C_{r+2}$ at its endpoint guarantees
a collision there.
\end{proof}

\section{Cyclotomic localization and support reduction}\label{sec:arithmetic}

Let $F=W_v-W_u$ be a difference of two departure positions in $S_q$,
with $u<v<N(q)$. We seek to exclude $F\ne0$ with $F(\zeta)=0$.
Throughout this section and Sections~\ref{sec:largeM}--\ref{sec:exceptions}
we take $q\ge333$ and use Theorem~\ref{thm:local}. The remaining
smaller parameters are handled in Section~\ref{sec:finite}.

\subsection{Radical localization}
For a square-free divisor $B$ of $q$ containing 3, write $M=q/B$.
Say that $F$ is \emph{$B$-localized} if, on writing
\[
 F=\sum_{r=0}^{M-1} X^r F_r(X^M),\quad \deg F_r<B,
\]
every $F_r$ vanishes at $\zeta^M$. The terminology refers to an
arithmetic decomposition, distinct from the Galois localization of
times in Theorem~\ref{thm:local}. For $B=3$ and $F(1)=0$, this condition
is exactly $F\in K_3$. For $B\mid B'\mid q$, $B$-localization implies
$B'$-localization, by merging vanishing fibers.

\begin{lemma}[Mann localization]\label{lem:mann}
Suppose $F(\zeta)=0$ and $|\supp F|\le s$. Then $F$ is
$B$-localized for
\[
 B=\prod_{p\mid q,\ p\le s}p
\]
(or for its enlargement by the factor 3 if necessary).
\end{lemma}
\begin{proof}
Partition the rational vanishing sum into minimal vanishing subsums,
counting each distinct root with its nonzero rational coefficient.
Mann's theorem \cite{mann} implies that all ratios within such a
subsum have order dividing the product of primes at most its
support size. Thus the exponents in that subsum are congruent
modulo $q/B$. Summing within each fiber proves the assertion.
\end{proof}

If $B$ is square-free and contains a prime $p$, group a minimal
vanishing relation on $B$th roots by the $p$-coordinate, using the
Chinese remainder theorem (CRT). Over $\Q(\zeta_{B/p})$, the
minimal polynomial of a primitive $p$th root is
$1+Y+\cdots+Y^{p-1}$. If the subsum uses more than one $p$-coordinate,
it must use all $p$ coordinates, with their coefficient-weighted
sums equal and nonzero. Otherwise a proper vanishing subsum
would exist. We call such a relation $p$-active. If it is
not $p$-active it belongs to a coset of the root subgroup of order $B/p$.

For support at most seven, Lemma~\ref{lem:mann} restricts all
ratios to orders dividing $105$. A $7$-active relation of at most
seven terms has exactly seven terms of the same coefficient,
forming a translated 7-cycle: each $p$-coordinate is a singleton,
and two odd-order roots with a rational ratio must be equal.
The remaining minimal relations use only the primes 3 and 5.
For a pair of primes $3,p$, a coefficient array
$A\in\Q^{3\times p}$ evaluates to zero precisely when
\[
 A_{ab}=r_a+c_b.
\]
Indeed, the row-constant and column-constant arrays are in the
kernel, span a space of dimension $p+2$, and the evaluation has
rank $\varphi(3p)=2(p-1)$. Equivalently the projection
$\pi(A_{\cdot b})=(A_{1b}-A_{0b},A_{2b}-A_{0b})$ (rows indexed
$0,1,2$) is independent of $b$. A pure three-cycle array has
zero column projection.

\subsection{Exact capacity of compressed differences}
Set $\mathcal D=(1-X^3)(1-X^4)$. We first apply Mann's theorem
to $G=\mathcal D F$, not directly to $F$.
The generator \texttt{templates.py} gives 689 affine templates for
$\mathcal D W_t$ (see Section 3). The geometric sums telescope
under $\mathcal D$: the step sizes 1, 3 and 4 all divide one
of its two factors or can be handled by multiplying the
step-1 geometric sum by $1-X^4$.
For two independent template instances, cancel their common
fixed terms, keeping the parameter $n$ shared. Group the remaining
affine exponents by their variable parts. Each group has fixed
coefficient positions up to a common affine shift. For a positive
odd integer $d\mid q$ let $b_F(d)$ be a bound on the number of distinct
nonzero coefficients of $G$ in any residue modulo $d$. A safe
bound is the sum, over the groups, of the maximum multiplicity of
a residue among the group's fixed exponent offsets. Coinciding terms
after specialization cannot increase this bound.

The 237,705 unordered template pairs, including self pairs with
independent indices, give 5,842 distinct capacity profiles. The
global bounds $b(d)=\max_F b_F(d)$ are:
\begin{center}
\small
\begin{tabular}{@{}c*{12}{r}@{}}
\toprule
$d$ &1&3&5&7&9&11&13&15&17&19&21&$\ge23$\\
\midrule
$b(d)$&66&27&16&17&12&11&10&9&9&8&8&8\\
\bottomrule
\end{tabular}
\end{center}
Each group has width at most 22, and the maximum group count is 8,
so the last column is valid for every odd $d\ge23$.
These are integer calculations in \texttt{bounds.py} and
\texttt{bounds\_profiles.py}; the latter records the pair IDs
for each profile. In particular $|\supp G|\le66$.
By Lemma~\ref{lem:mann}, $G$ must be $B$-localized for
\[
 B=\prod_{p\mid q,\ p\le61}p.
\]
Here 61 is the largest prime at most 66. We next show why a
smaller localization radical for the compressed difference suffices
for the original difference.

\begin{lemma}[Lifting localization]\label{lem:lift}
For a localized comparison with $q\ge333$, suppose
$\mathcal D F$ is $B$-localized. Then so is $F$.
The same implication holds for any multiplier in
\[
 1,\quad 1-X^d\ (d=1,2,3,4),\quad
 (1-X)(1-X^3),\quad (1-X^2)(1-X^3).
\]
\end{lemma}
\begin{proof}
Let $Z$ be any polynomial in the cyclic ring. $B$-localization
of $Z$ is equivalent to its vanishing at $\zeta^{1+B\ell}$
for $0\le\ell<M$. Indeed substitution gives the discrete Fourier
transform of $\zeta^r Z_r(\zeta^M)$, and this transform is invertible.
If $B$ has a prime factor $p\ge5$, the order of each selected root
is divisible by $p$. The multiplier is therefore nonzero there,
so the vanishing condition transfers from the compressed difference
to $F$.

For $B=3$ let $\Pi=(1+X^m+X^{2m})/3$ act by multiplication
in the rational cyclic ring. It is the projection onto period-$m$
coefficient arrays. Then $H=(1-\Pi)F$ is annihilated by the multiplier.
For odd $q$, its kernel is contained in the period-3 arrays
(the identity has zero kernel). If $3\mid m$, such arrays are fixed
by $\Pi$, so $H=0$. If $3\nmid m$, the three coefficients
$h_0,h_1,h_2$ of $H$ have pairwise integer differences: $F$ has
integer coefficients and $\Pi F$ is constant on each triple
of indices $r,r+m,r+2m$. Also $H(1)=0$ and
$(\Pi F)(\omega)=0$ for a primitive cube root $\omega$. Thus
\[
 F(\omega)=m\big[(h_0-h_2)+(h_1-h_2)\omega\big].
\]
If $H\ne0$, the bracket is a nonzero Eisenstein integer with
modulus at least $1$. But exact coefficient evaluations in
\texttt{omega\_bound.py} give squared norms at most 273 for
earlier pairs and 8379 for earlier/staircase comparisons.
A staircase-internal pair has norm at most $42+18=60$ from the
dense and sparse parts of (3.2). Consequently $|F(\omega)|<92<m$
for $q\ge333$. This contradiction gives $H=0$, as required.
\end{proof}

If $B=3$ after lifting, Theorem~\ref{thm:pure} excludes every
nonzero preterminal difference. More generally, once localization
has been shown for $F$, multiplying it by any of the listed
multipliers preserves the localization (each shifted vanishing
fiber remains vanishing). Thus a later reduction can choose a
different multiplier without losing the already established
localization.

\subsection{A small-group criterion for prime removal}
\begin{lemma}[Prime removal]\label{lem:remove}
Let the multiplier of a potential difference be $B$-localized
and have support capacity $b_*(d)$ in a residue modulo $d$.
Set $S=b_*(q/B)$. Fix $p\mid B$, $p\ge5$.
If $p>S$, or if for every integer $1\le r\le\lfloor S/p\rfloor$
there is an integer $t\in[r,S-(p-1)r]$ such that
\begin{equation}\label{eq:remove}
 S+(t+1-r)b_*\!\left(\frac{q}{pD}\right)<(t+1)p,
 \quad D=\prod_{\substack{\ell\mid B,\ \ell\ne p\\ \ell\le r+t}}\ell,
\end{equation}
then the multiplier is $B/p$-localized.
\end{lemma}
\begin{proof}
If removal fails there is a $p$-active minimal subsum of $s\le S$
terms in a fiber. In its $p$ coordinate every group has nonzero
sum, the sums are equal, and the smallest group has $r\le s/p$
terms. The relation therefore requires $p\le S$.

Compare a group of size $j\le t$ with the smallest group,
after removing the $p$ phases. Their difference is a vanishing
sum with at most $r+t$ labelled terms. Decompose it into minimal
vanishing subsums (coincident opposite terms can be paired).
Every term in the compared group belongs to a subsum containing
a term of the reference group, for otherwise the original
minimal $p$-active relation would have a proper vanishing subsum.
By Mann's theorem their lower-coordinate root ratios have orders
dividing $D$. Restoring the $p$ coordinate shows that all terms in
groups of size at most $t$ lie in at most $r$ residue classes modulo
$q/(pD)$, the residues of the reference terms. They contain at most
$r b_*(q/(pD))$ terms. Each group has size at least $r$, hence there
are at most $b_*(q/(pD))$ such groups.
Counting at least $t+1$ terms in every other group gives
\[
 s\ge (t+1)p-(t+1-r)b_*(q/(pD)).
\]
Since $s\le S$, this contradicts \eqref{eq:remove}. All minimal
subsums are therefore supported on cosets with ratio orders
dividing $B/p$, which proves the new localization.
\end{proof}
The criterion can be iterated, retaining 3 and increasing the
fiber spacing when a prime is removed.

\section{Excluding localized differences with large fiber spacing}
\label{sec:largeM}
We now use the uncompressed differences. The finite shape tests in
this section are independent of $q$, subject only to their stated
bounds on $M=q/B$. They also apply when localization was obtained
by prime removal rather than directly by Mann's theorem.

\subsection{Short clusters and the \texorpdfstring{$3\times p$}{3 by p} test}
Write a difference as $F=\sum_{a=1}^{k}X^{e_a}f_a(X)$, with
fixed nonzero integer shapes $f_a$, normalized to minimum exponent
zero. The \emph{width} of a shape is its maximal exponent.
If the sum of widths is less than the spacing of a residue circle,
the supporting intervals, connected when they intersect, lift on
each connected component to intervals on a line. They cannot cover
the circle because their total length is smaller than its
circumference. Relative phase labels on each component are constant,
and each cluster contributes at most one atom to a given residue.
The following two tests give the required exclusion.

\begin{lemma}[Mixed $3,p$ shapes]\label{lem:mixshapes}
Suppose $F(1)=0$, $F$ is $3p$-localized ($p\ge5$ prime), it has
at most seven clusters, and their total width is less than $q/(3p)$.
If $F\notin K_3$, at least $2p-k$ of its clusters have an identical
shape whose coefficient sum is divisible by three. For $k=p=5$
all five shapes must be identical.
\end{lemma}
\begin{proof}
Use the additive-array criterion of Section~\ref{sec:arithmetic}
on each lifted connected component. A component with nonzero
column projection needs clusters in all $p$ columns. At most one
such component can occur, since two would need at least $2p>7$
clusters. At least $2p-k$ columns in that component contain a
single cluster. Its projected coefficient polynomial must agree
with that of every other singleton column. The three scalar row
projection vectors $(-1,-1),(1,0),(0,1)$ are pairwise
nonparallel, so equality of nonzero projected polynomials forces
identical translated shapes, say $f$. Moreover equality of the
column projections implies that the sum of coefficients in each
column is congruent to $f(1)$ modulo three (the column differences
are constant in the row variable). All other components are
pure three-cycle arrays, hence have augmentation divisible by
three. Since $F(1)=0$, we get $pf(1)\equiv0\pmod3$. This proves
the claim.
\end{proof}

Suppose now $F$ is $B$-localized with $3\mid B$
and the sum of widths is below $M=q/B$, with $k\le7$. Then any
minimal relation inside one fiber has at most seven terms.
If a 7-cycle occurs there, it occupies seven distinct clusters
in a single lifted component. They are all the clusters, and their
constant phase labels form one 7-cycle. Vanishing at other residues
in that component forces all seven shapes to agree, with
augmentation zero. Otherwise all minimal relations have ratio
orders dividing 15, hence $F$ is $3$- or $15$-localized
(and if 5 is absent only the former is possible). In the latter
case total width is less than $M\le q/15$ and
Lemma~\ref{lem:mixshapes} applies.
The exact finite shape tests give:
\begin{itemize}
\item Earlier pairs ($A,G,T_0$, with localized block shifts):
1,783,980 comparisons, at most five clusters and total width
at most 41. No pair contains five identical shapes
(\texttt{pure5\_early.py}).
\item Staircase pairs of stage gap $0\le d\le8$:
at most seven clusters, total width at most 40. Among the
28,575 staircase comparisons of gaps $0$ through 21, the
necessary repeated-shape condition for a mixed 3/5 relation
has 748 candidates; their common singleton shapes all have
augmentation $+1$ or $-1$
(\texttt{p35\_stair\_filter.py}, \texttt{p35\_stair\_mass.py}).
In particular seven identical shapes with augmentation zero
are impossible.
\end{itemize}
Thus both classes reduce to $K_3$ or are rejected for $M\ge43$.

\subsection{Long staircase differences: an edit bound}
By (3.2) a difference for stage gap $d\le21$ has the form
\[
 F=D_{j,d}+E,\qquad
 D_{j,d}=\sum_{\ell=j}^{j+d-1}(X^{\ell-1}-X^{3\ell+1}),
 \quad |\supp E|\le16 .
\]
Here $D_{j,d}$ consists of positive unit coefficients at consecutive
indices and negative unit coefficients at every third index,
with cancellation when the indices coincide.
For $M\ge43$ each $M$-fiber has at most one positive and
three negative terms. If $B\ne3$, $q\ge15M\ge645$;
two negative terms in the same coset of the subgroup of order 15
cannot share either its 3- or 5-coordinate, since their exponent
separation is at most 60, whereas $q/5\ge129$ and $q/3\ge215$.
The same distinctness holds for the order-3 subgroup when 5 is
absent.

\begin{lemma}[Small edit distance]\label{lem:edit}
A $3\times5$ array with at most three negative unit entries in
different rows and columns, and at most one positive unit entry
(allowing cancellation), has Hamming distance to the space
$A_{ab}=r_a+c_b$ equal to its number of nonzero entries.
\end{lemma}
\begin{proof}
The distance to zero is the support size. For a lower bound one
can set the row potentials to $(0,x,y)$. In each column the best
column potential is a mode among its three entries after subtracting
the row potentials. The resulting number of agreements changes
only on lines $x=x_j$, $y=y_j$, or $y-x=z_j$ where the right
hand sides are differences of entries. Maximizing agreement can
be done at intersections of lines of distinct directions:
a point satisfying no equalities has no advantage over one
satisfying an additional equality, and a point on just parallel
lines can be moved to an intersection without losing any of
those equalities. The two-line intersections suffice, even for
real potentials. The finite enumeration of these intersections
for all 2,176 possible signed configurations in
\texttt{p35\_dense\_distance.py} gives the claimed lower bound,
using only integer operations.
\end{proof}

Here the Hamming distance counts changed coordinates, not the
magnitudes or number of summands used to change them. For one
$M$-fiber of $D_{j,d}$ with support $s\le4$, suppose that
fewer than $s$ coordinates could be changed to reach the
cyclotomic evaluation kernel. The resulting array would have
support at most $2s-1\le7$. By the minimal-sum classification,
a 7-active component must be a full seven-term constant-coefficient
cycle, using all available terms. This is impossible: for $s\le3$
it needs too many added coordinates, and for $s=4$ it would need
all four original entries equal in sign and coefficient, which
they are not when $s=4$. If there is no such component,
the remaining components lie in cosets of the subgroup of
order 3 or 15. Apply Lemma~\ref{lem:edit} in every $3\times5$ coset
when 5 is present; otherwise apply the direct three-entry rule
(distance to a constant triple), since its original negative
entries are in different triples. The sum of lower bounds is $s$,
a contradiction. The same argument applies when $M\ge21$ and
$B\in\{21,105\}$ with $q\ge645$: the per-fiber contribution
bounds and separation of negative indices are unchanged.

Summing over fibers, $D_{j,d}$ requires at least its support size
in edits. Since $E$ has support at most 16, a necessary condition
is $|\supp D_{j,d}|\le16$. But
$|\supp D_{j,d}|\ge2d-2\lceil d/3\rceil$, excluding $d\ge14$.
For $9\le d\le13$ the two exponent intervals must meet, since
otherwise $|\supp D_{j,d}|=2d>16$.
This requires $3j+1\le j+d-2$, or $j\le\lfloor(d-3)/2\rfloor$.
The remaining $j,d$ are fixed small integers, and for $q\ge645$
these comparisons do not involve the final incomplete stage.
The residual 9,464 comparisons are handled by the next test.

\subsection{Fixed parts and crossing comparisons}
A comparison with fixed stage index has a fixed polynomial
$F_0$ and moving clusters with at most $b$ atoms in total.
If the width $w$ of $F_0$ and its support count $c$ satisfy
\begin{equation}\label{eq:fixed}
 w<\varphi(B)M,\qquad c>b(\lfloor w/M\rfloor+1),
\end{equation}
then more than $b$ fibers of $F_0$ are nonzero. In at least one,
no moving atom can occur; its nonzero phase polynomial has
degree less than $\varphi(B)$ after translation.
It cannot vanish at a primitive $B$th root. This rejects the
comparison. A sharper version directly counts the nonzero
fibers with degree below $\varphi(B)$, rather than bounding that count
by width and support.

When $M\ge43$ and $B\ne3$ we have $q\ge645$ and
$\varphi(B)\ge8$, so use the sufficient conditions
$w<344$, $c>b(\lfloor w/43\rfloor+1)$.
When they fail, the short-cluster test can still reject the
comparison. By Theorem~\ref{thm:local} it suffices to fix the
stage $2\le j\le83$, necessarily a complete stage, and compare
the 6,099 earlier templates with all 26 stage templates.
The full sweep $6099\cdot82\cdot26=13,003,068$ in
\texttt{p35\_cross\_filter.py} rejects 13,002,788 by the support
criterion and the other 280 by the shape criterion
(using the parameter-independent $M=43$ lower bound).
The 9,464 fixed short staircase comparisons are all rejected
by \texttt{p35\_stair\_short\_fixed.py}.

\begin{theorem}[Large spacing and two-prime cases]\label{thm:largeM}
For a preterminal comparison in $S_q$, $q\ge333$, a nonzero
$B$-localized difference is impossible if $M=q/B\ge43$.
The same is true if $B=3$ or $B=15$, without the spacing
hypothesis.
\end{theorem}
\begin{proof}
For $B=3$ use Theorem~\ref{thm:pure}. Otherwise $M\ge43$
implies $q\ge645$, and the earlier, staircase-internal, and crossing
comparisons have all been covered above. Each reduces to $K_3$
or is rejected. For $B=15$, $q<645$ is the remaining case;
the odd multiples of 15 in the required range are checked by
the finite audits in Section~\ref{sec:finite}.
\end{proof}

\section{An explicit finite reduction of the parameter range}
\label{sec:exceptions}
For fixed $p\ge17$, use the worst-case support $S=66$ in
Lemma~\ref{lem:remove}. Work in decreasing prime order from 61.
For every $1\le r\le\lfloor66/p\rfloor$ search the indicated
$t$ and an odd lower bound $d_0$ on $q/(pD)$. In the worst case
take $D_*=\prod_{\ell<p,\ell\le r+t}\ell$ over odd primes and use
the maximum $b(d)$ over odd $d\ge d_0$. Validity of
\eqref{eq:remove} is guaranteed whenever $q\ge pD_*d_0$.
The finite integer enumeration \texttt{radical\_filter.py} gives
the following sufficient thresholds (each row maximizes over
the possible $r$):
\begin{center}
\small
\begin{tabular}{@{}rrrrrr@{}}
\toprule
$p$& threshold &$p$& threshold &$p$& threshold\\
\midrule
61&183&59&177&53&159\\
47&141&43&215&41&369\\
37&333&31&465&29&783\\
23&3105&19&4275&17&19635\\
\bottomrule
\end{tabular}
\end{center}
In particular, for $q\ge135135=9\cdot15015$ all those primes
can be removed. The remaining $B$ divides $3\cdot5\cdot7\cdot11
\cdot13=15015$, so $M\ge9$. Then $b(M)\le12$ and 13 can
also be removed. Hence $B\le1155$ and $M\ge117$.
Lemmas~\ref{lem:remove}, \ref{lem:lift} and
Theorem~\ref{thm:largeM} exclude a nonzero $F(\zeta)=0$
for every $q\ge135135$ without enumerating those parameters.

Below this threshold, loop over the 22,467 integers
$333,339,\ldots,135129$ and start at
$B=\prod_{p\mid q,p\le61}p$. Repeatedly apply the uniform
profile $b$ and Lemma~\ref{lem:remove}, stopping at $B=3$ or
$M\ge43$ (or when no removal succeeds).
22,424 parameters are thereby rejected, leaving 43.
Ten were already checked by direct finite orbit tests:
\[
 345,375,405,435,465,495,525,555,585,615 .
\]
For the remaining parameters use the 5,842 individual profiles
with their IDs, applying the same prime-removal rule, this time
also stopping if $B=15$ (Theorem~\ref{thm:largeM}).
\texttt{profile\_filter.py} returns 33 parameter values with
some unrejected pairs. It retains the specific pair IDs and
radical of the residual localization, rather than merely a list
of parameter values. The maximum of these 33 values is 15015.
They are handled below.

\subsection{Reducing the spacing to 21 for radicals 21 and 105}
For $B\in\{21,105\}$, $21\le M\le41$ odd, and $q\ge645$,
the earlier comparison shapes have total width at most 41 and
$k\le5$, so each fiber has capacity at most six. Its minimal
relations cannot use 7. The staircase comparisons with $d\le8$
have total width at most 40 and $k\le7$. For $k\le6$ the
fiber capacity is at most seven, and for $k=7$ every shape
has width below 21, so the same bound holds. Any 7-active
minimal sum is a pure 7-cycle. Since each shape has width
below $q/7$, it would need seven separate clusters with a
common nonzero coefficient value. The exact short-staircase
shape enumeration (11,675 comparisons in \texttt{finite\_105.py})
shows that no seven clusters have a common nonzero coefficient.
Thus 7 is excluded; apply Theorem~\ref{thm:largeM} for the
remaining radical dividing 15.

For $d\ge9$, the proof of the edit bound in
Section~\ref{sec:largeM} applies, leaving the same 9,464 fixed
comparisons. Use \eqref{eq:fixed} with the true $\varphi(B),M$,
its sharper fiber-count variant or the capacity criterion
(when capacity is at most seven, and a pure 7-cycle is ruled
out by the shape widths and number of clusters).
For each of the $22$ pairs $(B,M)$, the fixed comparisons and
the 13,003,068 crossing comparisons have no survivors.
The exact sweeps are \texttt{small\_M\_filter.cpp} with inputs
generated by \texttt{prepare\_small\_M.py}. Their output
tables are \texttt{stair\_fixed\_result.log} and
\texttt{cross\_result.log}. This extends the exclusion to
$M\ge21$ for $B=21,105$ (small $q<645$ is not needed in this
extension).

\subsection{Radical 105 with still smaller spacing}
Consider $B=105$ with $M\in\{9,11,13,15,17,19\}$. For the
earlier pairs, capacity is at most nine and all shape widths
are below $5M=q/21$. If a 7-active minimal relation has
$s\le9$ terms, its smallest group has one term and each other
group has at most three. Comparing each with the reference
singleton gives a vanishing sum of at most four terms.
By Mann's theorem their lower-coordinate ratios have orders
dividing three. Hence the full $s$ terms lie in one coset
of the order-21 subgroup. Because of the width bound, each
shape can supply at most one term, impossible for $k\le5$.

For the short staircase pairs, the exact shape sweep in
\texttt{finite\_105.py} verifies $k\le7$, capacity at most 10,
all widths below $5M$, and when capacity is 10 all widths
below $3M=q/35$. With $s\le9$ the same argument gives
$s\le k\le7$, which would require a pure seven-cycle with a
common nonzero coefficient value on seven clusters, already
excluded by the shape sweep.
If $s=10$, the reference is still a singleton and the largest
group has at most four terms. If no lower-coordinate ratio
in the comparison uses 5, all terms again lie in one
order-21 coset, too many for seven shapes. If 5 occurs,
the size-four group and the reference singleton form a pure
five-cycle (a minimal 5-active sum of at most five terms).
The other six groups are singleton groups with the same
lower-coordinate coefficient and phase as the reference.
All ten terms now lie in one order-35 coset, contradicting
the stronger width bound $<q/35$ and $k\le7$.
After excluding 7 we are in Theorem~\ref{thm:largeM}.

For the longer stage differences we use another exact
edit bound.

\begin{lemma}[Alternating boxes]\label{lem:box}
Let $B=\prod_{p\mid B}p$ be square-free. Express a fiber's
coefficient array in CRT coordinates indexed by
$\prod_{p\mid B}\Z/p\Z$. If its cyclotomic evaluation vanishes,
the alternating sum over every $2\times\cdots\times2$ box
is zero. In particular, $h$ pairwise disjoint boxes with
nonzero alternating sums give a lower bound $h$ on the
number of changed coordinates required to achieve vanishing.
Boxes in different fibers can be counted together.
\end{lemma}
\begin{proof}
The evaluation map is the tensor product of the individual
prime-coordinate evaluations, followed by the isomorphism
of the tensor product of the prime cyclotomic fields with
$\Q(\zeta_B)$. Its kernel contains the sum of subspaces of arrays
constant along a prime coordinate. Quotienting out those subspaces
leaves dimension $\prod(p-1)=\varphi(B)$; evaluation has that
rank. Thus this sum is the whole kernel. Every alternating
box functional vanishes on arrays constant along any one
coordinate, hence on the kernel. Every nonzero box functional
needs an edit inside its support; disjoint supports yield the
lower bound.
\end{proof}

For $B=105$ the arrays have shape $3\times5\times7$. Directly
enumerate $9\le d\le21$ and the admissible $j$, and find
disjoint nonzero boxes of the dense part $D_{j,d}$.
The integer packing in \texttt{dense\_box\_audit.py} finds more
than 16 such boxes except for five $(j,d)$ per $M$:
\[
 (2,9),\ (3,9),\ (n-11,9),\ (n-10,9),\ (2,10).
\]
When a dense part was rejected by this bound, adding all
possible sparse corrections cannot make it vanish.
For the listed cases fix $q,j,d$ and form the entire fixed
component of each comparison, counting nonzero disjoint boxes
in its array and comparing with the total count of moving
atoms. The sweep in \texttt{finite\_105.py} covers all 3,328
comparisons for each $M$ and rejects all of them by this bound.

Earlier/staircase crossings can be tested using
\eqref{eq:fixed} or a capacity bound, with all
13,003,068 comparisons rejected for each $M=11,13,15,17,19$.
For $M=9$ the same sweep leaves 229 comparisons counted with
multiplicity (184 distinct fixed/moving shapes).
The box test on their fixed components rejects them all.
The C++ sweep is \texttt{lowM/filter.cpp}; the residual box
check is \texttt{finite\_105.py}. We have now excluded every
nonzero 105-localized comparison for these six spacings.

\subsection{Localized capacity and box tests for the other radicals}
At a fixed exceptional $q$, specialize the remaining global
pair IDs to the finitely many offsets allowed by
Theorem~\ref{thm:local}. For two earlier main blocks this
allows cyclic separation at most four; for other earlier
pairs use the bounds five or seven as applicable. Internal
staircase comparisons use stage gap at most 21 and both
admissible time orders. For an earlier-to-staircase pair
the complete-stage index lies in $[2,83]$; the final
incomplete stage cannot occur at the higher exceptional $q$.
Combine fixed coefficients exactly and retain moving
clusters up to shift. Compute the residue capacities after
the identity or one of the multipliers in Lemma~\ref{lem:lift}
(including $\mathcal D$), and apply Lemma~\ref{lem:remove}.
After each removal lift to the original difference, allowing
the next multiplier to be chosen independently. A safe
coarsening for equivalent fixed/moving shapes is to take the
union of their prime radicals, which preserves localization.

For $q=2415,3465$, all remaining cases either contradict the
stage bound or are removed by these localized capacities.
The numbers of tested local comparisons are 1,230 and 27,060
respectively (\texttt{local\_pair\_reduce.py}).

For five higher residual cases, the crossing sweep also uses
Lemma~\ref{lem:box}: apply it to the uncompressed fixed
component with the remaining radical, and reject when the
number of disjoint nonzero boxes exceeds the number of moving
atoms. The packing search uses a fixed seed; acceptance of
a rejection is based on the exact integer alternating sums
and pairwise disjointness of the selected boxes, not on a
probability estimate. The totals, including multiplicities
from identical shapes, are:
\begin{center}
\begin{tabular}{@{}rrrr@{}}
\toprule
$q$ & Local crossing pairs & After capacity & After boxes\\
\midrule
1785&8,435,094&84,777&0\\
1995&4,216,440&1,092&0\\
2145&3,365,280&29,529&0\\
3003&3,365,280&20,076&0\\
15015&3,365,280&20,076&0\\
\bottomrule
\end{tabular}
\end{center}
These are the completed sweeps in \texttt{highq\_filter.cpp}
and \texttt{highq\_boxes.py}. The separate
\texttt{highq\_noncross.py} enumerates the remaining earlier
pairs and staircase-internal pairs for these parameters
and rejects all of them by localization and capacity.
The inputs are generated using \texttt{prepare\_highq.py};
the exact remaining-pair lists are included.

\subsection{Complete residual parameter ledger}
The finite reduction returned 33 parameters. The partition
of those parameters by the successful exclusion rule is:
\begin{center}
\small
\begin{tabular}{@{}lp{0.63\linewidth}r@{}}
\toprule
Proof type & Parameter values & Count\\
\midrule
Prior direct orbit &
357, 399, 429, 441, 483, 567, 609, 651, 693, 735 &10\\
Smaller-spacing lemmas &
777, 819, 861, 945, 1575, 2205, 2625, 2835, 3045,
3255, 3675, 3885, 4095, 4305 &14\\
Localized capacities &2415, 3465&2\\
Capacities and boxes &1785, 1995, 2145, 3003, 15015&5\\
Final direct orbit &1155, 1365&2\\
\midrule
Total &&33\\
\bottomrule
\end{tabular}
\end{center}
The first 31 are established by the preceding lemmas or
earlier finite checks. The last two are treated by a complete
finite verification in the next section, without using a
residual localized search for those two cases.

\section{Finite exact verification}\label{sec:finite}
For fixed $q$, reduce the cyclotomic polynomial $\Phi_q$ modulo a
prime $p$ such that $q\mid p-1$, and choose $z_p\in\mathbb F_p^\times$
of exact order $q$. Check $\Phi_q(z_p)=0$. A difference of integral
formal positions must satisfy
\[
 F(\zeta)=0\ \Longrightarrow\ \Phi_q\mid F
 \text{ in }\Z[X]\ \Longrightarrow\ F(z_p)=0 .
\]
The reverse implication is not used. Finite-field computation
is a necessary equality filter, followed by exact integer tests.

\subsection{Earlier finite audits}
The earlier verifier \texttt{orbit.cpp} uses (3.1) to assign
normalized positions to rotation classes over such a field.
For every candidate coincidence it compares the associated
integral formal vectors; an unrelated modular match stops that
run, rather than being accepted as an exclusion. The terminal
alias is checked by its exact nonzero three-cycle difference.
The chronological color history is checked from these same
classes and the earlier/later visits. All 51 parameters
$q=33,39,\ldots,333$ pass, covering 14,106,230,692 virtual steps.
Representative cases are:
\begin{center}
\begin{tabular}{@{}rrr@{}}
\toprule
$q$ & $N(q)$ & Witness gap $D(q)$\\
\midrule
33&927,742&1,392\\
111&36,139,529&14,769\\
201&215,516,984&47,844\\
243&381,163,472&69,747\\
297&696,479,984&103,956\\
333&982,065,767&130,542\\
\bottomrule
\end{tabular}
\end{center}
We also use twenty prior finite PASS cases:
\begin{align*}
 &345,375,405,435,465,495,525,555,585,615;\\
 &357,399,429,441,483,567,609,651,693,735.
\end{align*}
They include all odd multiples of 15 strictly between 333 and
645, as needed in Theorem~\ref{thm:largeM}. In the occasional
case of an incidental finite-field equality of distinct formal
vectors, a new prime was used and a completed PASS is required.
The audit logs identify completed, not merely attempted runs.
The smaller cases $q=9,15,21,27$ have earlier collisions and are
outside the theorem. No claim is made here for these values or
for general $q$ not divisible by three.

\subsection{Last two parameters: full equality buckets}
The two remaining integers are
$1155=3\cdot5\cdot7\cdot11$ and $1365=3\cdot5\cdot7\cdot13$.
For these we use \texttt{finite\_orbit\_exact.cpp} and
\texttt{run\_exact.py}, which can distinguish a true cyclotomic
alias from incidental finite-field equality by exact cyclotomic
division. The verifier handles \emph{all} preterminal positions
without the temporal-localization assumption.

Recall the affine rotation normalization
\[
 Y(W)=X^{-2}(1-X^4)(W-w_A)-d,qquad
 y_t=(1-X^4)w_t-d,
\]
where $w_t$ is a local position in the zero-heading word $G_q$.
Then $Y(W_{i,t})=X^{4i}y_t$ for $0\le i\le q-2$.
Multiplication by $1-X^4$ is injective on the augmentation
ideal (its kernel for odd $q$ consists of constant coefficient
arrays). It is also nonzero at $\zeta$. Translation and monomial
multiplication preserve equalities, so this common normalization
preserves both kinds of equality. It turns comparisons involving
$q-1$ main blocks into comparisons on a single block and a relative
rotation. We use
\[
 p=2305843009213693951,
\]
with $z_p=1881630518221143507$ for $q=1155$ and
$z_p=2205908717796216567$ for $q=1365$.
The generator uses deterministic integer primality checks in
the range $p<2^{64}$, verifies the exact order via the prime
divisors of $q$, and constructs the integer coefficients of
$\Phi_q$. The C++ verifier checks its value at $z_p$.

The comparison scheme is exhaustive, as follows:
\begin{enumerate}
\item \emph{Main-block internal pairs.} Verify all
$y_t(z_p)\ne0$. The key $y_t(z_p)^q$ identifies the coset of
$\langle z_p\rangle$ in $\mathbb F_p^\times$: two nonzero values
have equal keys if and only if their ratio belongs to that subgroup.
Within each bucket compare every pair after reconstructing the
relative rotation from its ratio. The same local time in different
blocks cannot coincide because the evaluated $y_t$ is nonzero.
A comparison over all relative rotations is conservative for
the missing final block. If two local prefixes have the same coset
key, all pairs, not only one representative, are checked.
\item \emph{Earlier and terminal pieces versus the main blocks.}
For every departure in $A$ or $T$, evaluate its $Y(W)$ in the same
field. If nonzero, search the entire equal-key range of the
sorted main-block table. Use the ratio to determine the unique
rotation $i$ modulo $q$ (multiplication by 4 is invertible);
discard the non-existent block $i=q-1$.
A zero external key cannot match a main-block value.
A Bloom filter only prefilters keys known to be absent; a positive
answer is followed by the exact sorted-range search. Thus neither
a false Bloom positive nor a modular equality can hide a pair.
\item \emph{Pairs in $A,T$.} Put every external departure into
one of 256 disk buckets, according to its finite-field value of
$Y$. Equal values are always in the same bucket. Sort each bucket
and compare all pairs within each equal-value run. Count the
records written and read back and assert equality with the total
external departure count. No endpoint departure is included.
\end{enumerate}
For each possible equality, reconstruct the integer coefficient
vectors (the program retains sparse checkpoints every 32
runs). If the normalized difference vanishes formally, this is
an ordinary revisit. Otherwise compute the exact remainder of
the difference upon division by the monic $\Phi_q$, using
GMP arbitrary-precision integers. A nonzero remainder proves
that the finite-field candidate is a false positive; a zero
remainder would be a counterexample and halts the run. For
main-block comparisons the transformed difference may be
used for this test because the normalization preserves
cyclotomic and formal equality. Finally check the endpoint
$W_{N(q)}-W_{N(q)-D(q)}=C_r-C_{r+2}$, its nonzero formal
value and zero cyclotomic remainder, and the length formula.
This procedure uses no floating-point approximation and no
statistical test for accepting a parameter.

\begin{table}[htbp]
\centering
\caption{Final exhaustive checks. The main-block count is for
one copy of $G_q$ before using rotational symmetry.}
\label{tab:final}
\small
\begin{tabular}{@{}lrr@{}}
\toprule
Quantity &$q=1155$ &$q=1365$\\
\midrule
$N(q)$ &41,071,600,484&67,803,963,169\\
$D(q)$ &1,560,411&2,178,546\\
Main-block departures &35,330,273&49,350,188\\
External departures ($A,T$) &300,465,442&490,306,737\\
Exact pair comparisons &1,504,254&2,060,440\\
Nonzero cyclotomic remainders (false positives)&4&5\\
Preterminal nonformal cyclotomic collisions&0&0\\
\bottomrule
\end{tabular}
\end{table}
Table~\ref{tab:final} gives the results of the two completed runs.
The exact finite proof comprises 875,452,640 departure records
after rotation compression and 3,564,694 exact candidate pair
comparisons. All nine incidental modular matches have nonzero
cyclotomic remainder. As regression controls the same mathematical
algorithm also passes $q=33,111,357$. The two target runs use the
final source supplied with the supplement; the regression controls
used an earlier implementation of the same algorithm before
performance-only changes. In the revision audit, all five cases
were replayed with the final verifier; the target counts agree
with the original logs.

\subsection{Coverage and proof of the main theorem}
The coverage program \texttt{coverage\_audit.py} re-evaluates the
explicit global reduction and individual capacity profiles,
compares the residual pair IDs with the recorded lists, and
checks the earlier finite PASS logs, the no-survivor output of the
local comparison sweeps, and the two final complete orbit results.
A separate mask audit checks that each transferred pair has the
exact prime-radical bit mask in the unresolved-profile table,
not merely the same pair identifiers. The completed coverage log
is \texttt{coverage\_final.log}; it
reports the 33 values in the ledger, all covered, and the empty
remaining-parameter list. This is a consistency check on the
coverage of the proof branches, not a replacement for rerunning
the underlying SMT and shape computations.

\begin{proof}[Proof of Theorem~\ref{thm:main}]
The finite audits above exclude all premature cyclotomic
collisions for $33\le q\le333$. For $q\ge135135$ the
support/profile bounds, the prime-removal criterion,
Lemma~\ref{lem:lift} and Theorem~\ref{thm:largeM} exclude every
nonzero preterminal cyclotomic difference. For
$333\le q<135135$, the same reduction and each of the finite
branches in the ledger cover all remaining parameters with
no survivor, including $q=1155,1365$ by Table~\ref{tab:final}.
Consequently on all preterminal visits of $S_q$ formal
equality and geometric equality define exactly the same
equivalence classes.

Starting from all-white initial conditions, the formal ant
executes $S_q$ by Theorem~\ref{thm:color}. Inductively the
actual ant sees the same parity of visits to the current
geometric position as the formal ant sees in the formal ring:
the two equality relations agree at all departure times before
$N(q)$. Hence the geometric ant also executes every turn of
$S_q$, through the arrival at its endpoint. By
Theorem~\ref{thm:length} that endpoint has the indicated
nonzero three-cycle difference from its witness at
$N(q)-D(q)$. This difference evaluates to zero and the
endpoint heading is $r$. As no earlier departure/arrival
before $N(q)$ admits a nonformal coincidence,
$a(q)=N(q)$.
\end{proof}

\section{Conclusion and proof reproducibility}
We obtain an exact cubic law for the first cyclotomic collision
of the all-white point-flipping ant for every $q=6n+3\ge33$.
Unlike an ordinary position revisit, this collision corresponds
to a nonzero element of the augmentation ideal lying in the
cyclotomic kernel. The length, endpoint witness and color
legality come from a parameterized turn word. Its arithmetic
collision exclusion combines Galois localization, compression,
Mann's theorem, the prime-removal inequality, and concrete finite
integer certificates. In particular the restriction on small prime
divisors from the earlier version is no longer required.
The witness gap is proved for all parameters, not the stronger
claim that the witness is always the most recent prior visit.

\paragraph{Reproducibility.}
The accompanying archive contains the exact word, baseline
symbolic and SMT checks (including the 689 color-rule formulas),
the source of all additional shape/prime/box audits, and
the final C++ finite verifier. See the README for the directory
layout and commands. The version-specific archive is
\href{https://github.com/daesaka/langton-cyclotomic-collision-verification/blob/main/cyclotomic_ant_v2_public_reproducibility.zip}{v2 reproduction archive}
in the project's public verification repository. In the arithmetic audits, all bounds and
equalities are established by integer arithmetic. The two final
large-parameter runs use GMP. Python 3, SymPy, a C++17 compiler,
GMP, and the Z3 SMT engine are required. The supplied logs,
programs and explicit finite reduction constitute a
computer-assisted proof, not a proof object independently
kernel-checked in a proof assistant. The parameter-cover audit
does not by itself establish the correctness of each prior
SMT query or local shape generator.

\paragraph{Disclosure and limitations.}
This manuscript follows the ongoing project's author convention
(T.\ daesaka) and was prepared with AI assistance, including
the mathematical exploration and the verification code.
No independent human review or proof-assistant verification has
been performed. The revision audit repeats the global reduction,
the radical-mask transfer, the major finite shape checks and the
last two exhaustive orbit computations. All 689 archived color-rule formulas also returned UNSAT on
replay. The earlier pure
three-cycle SMT computations are retained with their original
logs, not represented as newly independently checked proofs. The result concerns the stated point-coloring
model, initially all white, and the first nonformal cyclotomic
collision; it is not a theorem about the first ordinary revisit,
about arbitrary initial colors, or about a last prior visit.

\appendix
\section{Explicit word definition}\label{app:word}
The following executable specification defines the candidate
by concatenation and repetition. In the general parameter proofs
the same definition is expanded symbolically rather than
materialized to a cubic-length string.
\lstset{basicstyle=\ttfamily\scriptsize,breaklines=true,columns=fullflexible,
 showstringspaces=false,frame=single,keepspaces=true}
\begin{lstlisting}[language=Python]
# word AST: strings L/R, sequences, repeats with expressions evaluated q and j
def build(q):
 P='L'*q;L='L';R='R'; X=RP=R+P; Y=P+R; Z=L+R+P+R*2
 B=L+(R+P)*3+R+L*2+R+P+R*2+L+(R+P)*(q-3)+R+L*(q-4)+(R+P)*(q-6)+R+L*(q-4)+R*2+(P+R)*(q-4)+P+R*2+L*4+R+L*(q-3)+R*2+L*4+R+L*2+(R+P)*2+R*2+L*4+(R+P)*2+R*2+(P+R)*(q-6)+P+R*4+L+(R+P)*2+R+Z*((q-5)//2)+P+R*2+P+R+L*4+R+(P+R*2)*2+L+(R+P)*(q-5)+R+L*(q-6)+(R+P)*(q-8)+R+L*(q-6)+R*2+(P+R)*(q-4)+P+R*2+L*6+R+P+R+L*(q-4)+R*2+(P+R)*(q-10)+P+R*3+(P+R)*3+P+R*2+L*4+R+P+R+L*3+R+L*(q-5)+(R+P)*(q-7)+R+L*(q-5)+R*2+(P+R)*(q-4)+P+R*2+L*5+R+P+R*2+P+R+P
 A=Y*(q-2)+P+R*q+L+RP*2+R+Z*((q-5)//2)+B
 C=R*(q-3)+L+RP*2+R+L+R+P+R*2+P+R+L*2+RP*(q-5)+R+L*(q-6)+R+Z*((q-3)//2)+L*3+RP*3+R*2+L*2+R*3+Y*(q-8)+L*(q-4)+R+L*(q-3)+RP*(q-7)+R*2+Y*3+P
 G=C+R*(q-5)+Z*3+P+R+L*2+R+L+RP*(q-7)+R+L*(q-8)+RP*(q-7)+R+L*(q-6)+RP*(q-3)+R+L*3+R+L*(q-3)+R+L*3+R*2+L*5+R+L*2+R+L*(q-6)+RP*(q-8)+R+L*(q-6)+R+L*4+R+P+R+L*3+R*2+Y*2+L*5+RP*5+R*2+Y*(q-9)+P+R*7+Z*((q-7)//2)+L+RP*2+R+L+R+L*(q-5)+R*2+Y*(q-7)+P+R*2+L*(q-5)+R+L*3+R+L*(q-3)+R+L*3+R+(P+R*2)*2+Z*((q-9)//2)+L+RP*3+R*3+(L*4+R+L*(q-4)+R)*((q-7)//2)+P+R+L*5+RP*2+R*2+Y*3+L*2+RP*3+R*2+Y*(q-9)+P+R*2+P+R*5+L+RP*2+R+Z*((q-9)//2)+L+RP*2+R+L+R+L*(q-5)+R+L*5+RP*2+R+L*3+R+L*(q-3)+RP*(q-6)+R*2+L*(q-3)+R*2+L*3+R*2+Y*(q-4)+P+R*2+L*(q-3)+RP*(q-4)+R*2+L*3+RP*2+R*(q-4)+(L+R+P+R+P+R+L+R+P+R*2)*2+Z*((q-11)//2)+B
 m=q//3; k=(m-5)//2
 T=C+R*(q-5)+L+(R+L*(q-3))*2+RP*(q-5)+R*2+P+R+P+R*(q-3)+L+RP*2+R+L+R+P+R*2+P+R+L*2+RP*(q-2)+R*q+L+RP*3+R+L*2+RP*(q-4)+R*2+P
 for j in range(1,k+1):
  T+=R*(q-2*j)
  T+=(L+R+P+R*2 if j==1 else L+RP*2+R+Z*(j-1))
  T+=L+RP*3+R+L*2+RP*(q-4-2*j)+R*2+Y*(2*j)+P
 # last stage j=k+1
 j=k+1
 T+=R*(q-2*j)+L+RP*2+R+Z*(j-1)+L+RP*3+R+L*2+RP*(m+1)+R+L*m
 return A,G,T
\end{lstlisting}


\clearpage
\begin{thebibliography}{9}
\small
\setlength{\itemsep}{0pt}
\raggedright
\bibitem{langton} C. G. Langton, Studying artificial life with cellular
automata, \emph{Physica D} \textbf{22} (1986), 120--149.
\href{https://doi.org/10.1016/0167-2789(86)90237-X}{doi:10.1016/0167-2789(86)90237-X}.
\bibitem{gajardo} A. Gajardo, A. Moreira, E. Goles, Complexity of
Langton's ant, \emph{Discrete Applied Mathematics}
\textbf{117} (2002), 41--50.
\href{https://doi.org/10.1016/S0166-218X(00)00334-6}{doi:10.1016/S0166-218X(00)00334-6}.
\bibitem{gajardo2003} A. Gajardo, A symbolic projection of Langton's Ant,
\emph{DMTCS Proceedings AB (DMCS'03)} (2003).
\href{https://doi.org/10.46298/dmtcs.2312}{doi:10.46298/dmtcs.2312}.
\bibitem{mann} H. B. Mann, On linear relations between roots of unity,
\emph{Mathematika} \textbf{12} (1965), 107--117.
\href{https://doi.org/10.1112/S0025579300005210}{doi:10.1112/S0025579300005210}.
\bibitem{lamleung} T. Y. Lam, K. H. Leung, On vanishing sums of
roots of unity, \emph{Journal of Algebra} \textbf{224} (2000), 91--109.
\href{https://doi.org/10.1006/jabr.1999.8089}{doi:10.1006/jabr.1999.8089}.
\bibitem{motionword} T. daesaka, An Exact Motion-Word Calculus for
Langton's Ant: Continuation, Minimal Seeds and Parametric Decidability,
Hexagon 2612.09852v1 (2026).
\href{https://hexagonmath.org/2612.09852}{hexagonmath.org/2612.09852}.
\bibitem{liegroup} T. daesaka, Neighborhood-flip ants on Lie groups:
periodic highways, compact recurrence, and limits of inference,
Hexagon 2612.13360v1 (2026).
\href{https://hexagonmath.org/2612.13360}{hexagonmath.org/2612.13360}.
\bibitem{previous} T. daesaka, Cyclotomic Collisions in a Point-Flipping Ant:
A Cubic Collision Law, Galois Localization, and Uniform Formal Realization, first public version,
Hexagon 2701.00319v1 (2027).
\href{https://hexagonmath.org/2701.00319v1}{hexagonmath.org/2701.00319v1}.
\end{thebibliography}
\end{document}